\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={An Explicit Path-Constant Formula for Composite Wythoff Position Maps},
  pdfauthor={Chunqing Liu and Chuyu Liu},
  pdfsubject={A note on the classical affine formula and Zeckendorf representations},
  pdfkeywords={Wythoff sequences, Fibonacci word, Zeckendorf representation}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\thepage}
  \fancyfoot[L]{\footnotesize Licensed under
    \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\vect}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\N}{\mathbb N}
\newcommand{\ph}{\varphi}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Paths}{\mathcal P}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries An Explicit Path-Constant Formula\\
 for Composite Wythoff Position Maps\par}
\vspace{9pt}
{\large Chunqing Liu\qquad Chuyu Liu\par}
\end{center}

\begin{abstract}
\noindent
In the classical affine formula for a composition of Wythoff position
maps, a single constant records the order of the factors. Write
\(\ell_s=1\) or \(2\) according as the \(s\)th factor from the left is
the lower or upper map, and put \(r_s=\ell_1+\cdots+\ell_s\).
The constant subtracted in the formula is the Fibonacci sum
\(\sum_{\ell_s=1}F_{r_s-1}\). The complementary sum
\(\sum_{\ell_s=2}F_{r_s}\) gives the first value minus one. At fixed
total weight \(r\), each sum takes every value from \(0\) to \(F_{r+1}-1\)
once. This expository note derives both sums from four floor identities and
identifies them with the digit formulas of Dekking and Lang, respectively.
As a consequence, one signed sum for the reversed path, taken modulo
\(F_{r+2}\), recovers the original constant and path at known weight.
\end{abstract}
\noindent\textbf{Keywords.} Wythoff sequences, Fibonacci word, composition, Zeckendorf representation.\\
\textbf{MSC2020.} Primary 11B39. Secondary 11A63, 68R15.

\section{The original question}\label{sec:question}
The substitution \mbox{\(1\mapsto12,\ 2\mapsto1\)} generates the Fibonacci
word \(12112121\ldots\) from \(1\). We return to the question that drew us
to this word. How does the order of its two position maps affect their
composition? See~\cite{oeis} for the associated sequences.

Number positions from \(1\). With \(\ph=(1+\sqrt5)/2\), the positions of
the \(n\)th \(1\) and the \(n\)th \(2\), respectively, are
\begin{equation}\label{eq:maps}
 W_1(n)=A(n)=\fl{n\ph},\qquad
 W_2(n)=B(n)=\fl{n\ph^2}=A(n)+n \qquad(n\in\N).
\end{equation}
Here \(\N=\{1,2,\ldots\}\). We verify the position interpretation in
Section~\ref{sec:proof}. For a nonempty path \(L=\ell_1\cdots\ell_p\)
on \(\{1,2\}\), put \(r_0=0\) and
\begin{equation}\label{eq:path}
 W_L=W_{\ell_1}\circ\cdots\circ W_{\ell_p},\qquad
 r_s=\sum_{j=1}^s\ell_j,\qquad r=\wt(L)=r_p .
\end{equation}
The rightmost map acts first. For example, \(W_{12}(n)=A(B(n))\).
We take \(F_0=0,\ F_1=1\) and
\(F_{j+1}=F_j+F_{j-1}\) for all integer \(j\), so \(F_{-1}=1\) and \(F_{-2}=-1\).

\begin{theorem}[Classical affine formula]\label{thm:affine}
For every such path and every \(n\ge1\),
\begin{equation}\label{eq:affine}
 \begin{aligned}
 W_L(n)&=F_{r-2}A(n)+F_{r-1}B(n)-C_L\\
       &=F_rA(n)+F_{r-1}n-C_L,
 \end{aligned}
 \qquad C_L=\sum_{s:\,\ell_s=1}F_{r_s-1}.
\end{equation}
\end{theorem}
Carlitz, Scoville and Hoggatt proved the second form and gave the
recurrence for the constant~\cite[pp.~19--22, Thm.~13, (6.5)--(6.7)]{csh}.
Kimberling gave the first form for length \(k\ge2\)
\cite[pp.~3--4, Thm.~5]{kim}. His weight \(m\) counts the letters \(b\),
so \(r=k+m\) under \(a=A,\ b=B\). The sum in~\eqref{eq:affine} expands
the same recurrence. We compare its complementary sum with
Lang's bijection in Section~\ref{sec:rank} and translate the constant
itself into Dekking's notation in Section~\ref{sec:digits}.

\newpage
\section{Right composition and first differences}\label{sec:proof}
\begin{lemma}[{\cite[pp.~2--3, Lemmas 1--4]{kim}}]\label{lem:four}
With juxtaposition denoting composition,
\begin{equation}\label{eq:local}
 \begin{aligned}
 AA&=B-1, & AB&=A+B,\\
 BA&=A+B-1, & BB&=A+2B .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write \(n\ph=a+\theta\), where \(a=A(n)\) and \(0<\theta<1\) by
irrationality. Put \(b=a+n\). Since \(\ph^2=\ph+1\),
\begin{equation}\label{eq:floors}
 a\ph=b-\theta/\ph,\qquad b\ph=a+b+\theta/\ph^2 .
\end{equation}
Both corrections have magnitude strictly between zero and one. Taking
floors gives \(A(a)=b-1\) and \(A(b)=a+b\). Adding the argument to each
identity gives the two formulas for \(B\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
Allow the empty prefix \(\varepsilon\) of weight zero, with
\(W_\varepsilon(n)=n=B(n)-A(n)\) and \(C_\varepsilon=0\).
This is~\eqref{eq:affine} at \(r=0\). If a prefix \(P\) of weight \(t\)
has the stated form, then \(W_{Pj}=W_P\circ W_j\). Substitution
from~\eqref{eq:local} gives
\begin{equation}\label{eq:append}
 \begin{aligned}
 W_{P1}&=F_{t-1}A+F_t B-(C_P+F_t),\\
 W_{P2}&=F_t A+F_{t+1}B-C_P .
 \end{aligned}
\end{equation}
Thus the weights become \(t+1,t+2\), respectively, and
\begin{equation}\label{eq:rec}
 C_{P1}=C_P+F_t,\qquad C_{P2}=C_P .
\end{equation}
In particular \(C_1=C_2=0\), and the coefficients give \(A,B\) at the
two one-letter paths. At step \(s\) a \(1\) contributes
\(F_{r_{s-1}}=F_{r_s-1}\), while a \(2\) contributes zero. Summing proves
the first form, and \(B(n)=A(n)+n\) gives the second.
\end{proof}
For example, appending \(2i\) copies of \(1\) adds
\(\sum_{j=0}^{2i-1}F_{t+j}=\sum_{h=1}^i F_{t+2h}\) by pairing terms.
One more \(1\) adds \(F_{t+2i}\). This recovers the block rules in
\cite[Sec.~4, Thm.~8, pp.~5--6]{kim}.

\begin{corollary}\label{cor:three}
For \(\wt(L)=\wt(M)=r\ge1\), let \(\theta=\{n\ph\}\) denote the fractional part of \(n\ph\). Then
\begin{align}
 W_L(1)&=F_{r+1}-C_L,\qquad W_L(n)-W_M(n)=C_M-C_L,\label{eq:first}\\
 W_L(n+1)-W_L(n)&=
 \begin{cases}
 F_{r+1} & 0<\theta<\ph^{-2},\\
 F_{r+2} & \ph^{-2}<\theta<1 .
 \end{cases}\label{eq:steps}
\end{align}
\end{corollary}
\begin{proof}
Evaluate~\eqref{eq:affine} at \(1\), then compare the two paths at \(n\). The step of \(A\) is
\(\fl{\ph+\theta}\), equal to \(1\) below \(2-\ph=\ph^{-2}\) and \(2\)
above. Equality would make \((n+1)\ph\) integral. The two cases occur
at \(n=2,1\), respectively. The step of \(W_L\) is \(F_r\fl{\ph+\theta}+F_{r-1}\).
\end{proof}

Taking \(L=UV\), \(M=VU\) in~\eqref{eq:first} gives the constant
difference of~\cite[p.~22, Thm.~14]{csh}.

To verify~\eqref{eq:maps}, write \(1\) at the long steps of \(A\) and \(2\)
at the short ones. The first \(m\) letters contain \(A(m+1)-1-m=
\fl{(m+1)/\ph}\) ones and hence \(\fl{(m+1)/\ph^2}\) twos. These counts
first reach \(n\) when \(m+1\) exceeds \(n\ph\) and \(n\ph^2\), respectively,
so the positions are \(A(n),B(n)\). Under the substitution the
\(j\)th block has length \(A(j+1)-A(j)\) and starts with its only \(1\).
The \(n\)th block therefore starts at \(A(n)\) by telescoping. The word
is fixed and begins with \(1\). Thus the larger step in~\eqref{eq:steps}
occurs precisely at \(n\in A(\N)\), the smaller at \(n\in B(\N)\),
in agreement with~\cite[p.~530, (15)]{add}.

\newpage
\noindent\textit{Kimberling's question.}
At the end of his account of the Thue--Morse, Fibonacci, and Kolakoski
words, Kimberling~\cite[p.~8]{kim2023} asks whether successive differences
of every Wythoff composite are Fibonacci numbers. This was one of the
questions that led us to the path constants. Corollary~\ref{cor:three}
answers it affirmatively: for weight \(r\ge1\), the larger gap
\(F_{r+2}\) occurs at the lower Wythoff positions and the smaller gap
\(F_{r+1}\) at the upper Wythoff positions. In particular, the entire gap
sequence is independent of the path of given weight. This also follows
directly from the classical composition formula~\cite[Thm.~13]{csh}
and~\cite[Thm.~5]{kim}, together with the general first-difference
lemma of Allouche and Dekking~\cite[Lemma~8]{allouchedekking}.
The constant difference of two distinct paths of the same weight,
in~\eqref{eq:first}, is a separate statement.

\section{A complementary sum at fixed weight}\label{sec:rank}
The sum for \(C_L\) treats the two letters differently. The missing
terms have a simple interpretation if we tile cells \(1,\ldots,r\)
from left to right, using a tile of length \(\ell_s\) ending at \(r_s\).
Give cell \(j\) the value \(F_{j-1}\).

\begin{proposition}[First values and ranks]\label{prop:rank}
Let \(\Paths_r\) be the paths of weight \(r\ge1\). Then
\begin{equation}\label{eq:rank}
 \rho(L):=W_L(1)-1=F_{r+1}-1-C_L=\sum_{s:\,\ell_s=2} F_{r_s}.
\end{equation}
The last sum is the Zeckendorf expansion of \(\rho(L)\), using nonconsecutive
indices at least \(2\). Both \(L\mapsto\rho(L)\) and \(L\mapsto C_L\)
map \(\Paths_r\) bijectively onto \(\{0,\ldots,F_{r+1}-1\}\).
\end{proposition}
\begin{proof}
The cells have total value \(\sum_{j=1}^r F_{j-1}=F_{r+1}-1\), by
telescoping \(F_{j-1}=F_{j+1}-F_j\). The single cells contribute \(C_L\).
A double tile ending at \(j\) contributes \(F_{j-2}+F_{j-1}=F_j\).
This proves~\eqref{eq:rank} by~\eqref{eq:first}.

The double tiles have nonconsecutive endpoints in \(\{2,\ldots,r\}\).
Conversely, given any such subset, cover \(j-1,j\) for each chosen
\(j\) and fill all remaining cells singly. This recovers exactly one path.

For completeness, the sums over these subsets give each integer in the
claimed range once. For \(r=0,1\) only the empty sum occurs. For \(r\ge2\)
the choices omitting \(r\) and those containing \(r\) give, by induction,
\begin{equation}\label{eq:split}
 \{0,\ldots,F_r-1\}\quad\text{and}\quad
 F_r+\{0,\ldots,F_{r-1}-1\},
\end{equation}
respectively, since choosing \(r\) excludes \(r-1\). These intervals
are disjoint and consecutive. Reflection in~\eqref{eq:rank} gives the
claim for \(C_L\).
\end{proof}

The endpoint sum expresses Lang's Wythoff--Zeckendorf bijection in prefix notation
\cite[pp.~322--323, (1.5)--(1.9), and pp.~329--330, Prop.~2]{lang}.
To obtain his representation of \(N=W_L(1)>1\), omit the trailing \(1\)'s
of \(L\), since \(A(1)=1\). The \(j\)th \(2\) from the left then has
endpoint \(2j\) plus the number of preceding \(1\)'s, precisely the
index in his sum for \(N-1\). At fixed \(r\) the omitted tail is
restored uniquely. The all-\(1\) path gives \(N=1\).
Lang's tree pairs \(1,\ldots,F_{r+1}\) with \(0,\ldots,F_{r+1}-1\)
at level \(r\)~\cite[pp.~326--327 and Fig.~2, p.~336]{lang}. See~\cite{oeis} for the corresponding representation tables.

\newpage
For instance, \(L=2112\) has prefix weights \(2,3,4,6\). Its single tiles
give \(C_L=F_2+F_3=3\), and the double tiles give
\(\rho(L)=F_2+F_6=9\). Indeed \(W_L=3A+5B-3\) starts at \(10\).

\begin{table}[!h]
\centering
\caption{Weight five, in increasing order of first value, from~\eqref{eq:rank}.}
\label{tab:five}
\medskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcccccccc@{}}
\toprule
\(L\) & \(11111\)& \(2111\)& \(1211\)& \(1121\)& \(221\)& \(1112\)& \(212\)& \(122\)\\
\midrule
\(\{r_s:\ell_s=2\}\) & \(\varnothing\)& \(\{2\}\)& \(\{3\}\)& \(\{4\}\)& \(\{2,4\}\)& \(\{5\}\)& \(\{2,5\}\)& \(\{3,5\}\)\\
\(\rho(L)\) & 0&1&2&3&4&5&6&7\\
\(C_L\) & 7&6&5&4&3&2&1&0\\
\bottomrule
\end{tabular*}
\end{table}

\noindent
Table~\ref{tab:five} illustrates why \(W_L(1)-1\) is a rank starting at zero.
Indeed, by~\eqref{eq:first}, for every \(n\) the paths have the same
order and give consecutive integers. For \(L=2111\) one obtains
\(C_L=F_2+F_3+F_4=6\). Thus the entry for \(baaa\) in
\cite[p.~5, Table~3]{kim} needs a constant term \(-6\), as
\(B(A^3(1))=2\) whereas \(2A(1)+3B(1)=8\).

\section{Digit blocks and a local interchange}\label{sec:digits}
Replace \(1\) by \(0\) and \(2\) by \(10\) in path order to obtain digits
\(d_0,\ldots,d_{r-1}\), starting at \(F_2\). Carlitz, Scoville and Hoggatt
\cite[pp.~527--529, (4), (6) and the theorem on p.~529]{add} prepend
these blocks to the digits of \(n-1\) to obtain \(A(n)-1\) and \(B(n)-1\),
respectively.

\begin{proposition}\label{prop:digits}
In high-to-low order put \(w=d_{r-1}\cdots d_0\).
The sequence \(W_L(n)-1\), \(n\ge1\), lists in increasing order all
nonnegative integers whose Zeckendorf expansions end in \(w\), allowing
leading zeros. Moreover,
\begin{equation}\label{eq:zero}
 C_L=\sum_{\substack{1\le k<r\\d_k=d_{k-1}=0}} F_k .
\end{equation}
\end{proposition}
\begin{proof}
Choose \(q\ge1\) with \(n\le F_{q+1}\). By Proposition~\ref{prop:rank} write
\(n-1=\rho(M)\) with \(\wt(M)=q\). Then \(W_L(n)-1=\rho(LM)\).
The digits of this rank in increasing index order are the string for
\(L\) followed by that for \(M\), since each \(2\) ending at \(j\) places
a one at \(F_j\). Conversely, removing the first \(r\) low digits leaves
an arbitrary admissible string, which represents some \(n-1\).
The final zero of the removed block separates the two strings. Strict increase follows from~\eqref{eq:maps}.

For \(k\ge1\) a zero in cell \(k+1\) denotes a single tile exactly when
cell \(k\) also carries zero. The first cell, if single, contributes
\(F_0=0\). This gives~\eqref{eq:zero}.
\end{proof}

Since \(d_{r-1}=0\), Dekking's formula~\cite[Thm.~2, p.~4, and
Prop.~3, p.~8]{dek} gives \(R_w(n)=F_rA(n)+F_{r-1}n+\gamma_w\).
Here \(R_w=W_L-1\), so \(-\gamma_w=1+C_L\), exactly his sum over pairs
of zeros plus one for \(r>1\). For \(r=1\), \(R_0=A-1\).
For \(L=2112\) we have \(w=010001\), with pairs at \(k=2,3\).

\begin{corollary}[Adjacent interchange]\label{cor:exchange}
If \(\wt(P)=t\) and \(Q\) is any suffix (empty words allowed),
\begin{equation}\label{eq:exchange}
 C_{P21Q}-C_{P12Q}=W_{P12Q}(n)-W_{P21Q}(n)=F_{t+1}.
\end{equation}
\end{corollary}
\begin{proof}
Only the single tile in \(12\) changes its contribution, from \(F_t\)
to \(F_{t+2}\). All endpoints in \(Q\) stay fixed. Now use~\eqref{eq:first}.
\end{proof}
The first line of~\cite[p.~22]{csh} prints \(F_{t+1}\)
for the increment from \(P\) to \(P21\). Since \(P2\) has weight \(t+2\),
(6.6) there gives \(F_{t+2}\). For example, \(C_{121}=F_3=2\).

\newpage
\section{Recovering the constant after reversal}\label{sec:reverse}
Reading a path backwards reflects its double tiles. An alternating sign
turns this reflection into an integer linear transformation. Write
\(L^R=\ell_p\cdots\ell_1\). This reverses the word. It does not invert
the map. Allow \(L=\varepsilon\), with \(\rho(\varepsilon)=0\).
Set \(J(L)=\{r_s:\ell_s=2\}\) and define
\begin{equation}\label{eq:coordinates}
 \vect{\rho(L)}{\sigma(L)}=\sum_{j\in J(L)}\vect{F_j}{F_{j-1}},
 \qquad
 \vect{\rho^-(L)}{\sigma^-(L)}=\sum_{j\in J(L)}(-1)^j\vect{F_j}{F_{j-1}}.
\end{equation}

\noindent
Thus \(\sigma(L)\) is the classical shift \(e(\rho(L))\) of
\cite[p.~528, (8)]{add}, with \(e(0)=0\).

\begin{proposition}[Reversal]\label{prop:reversal}
For every path of weight \(r\ge0\),
\begin{equation}\label{eq:matrix}
 \vect{\rho^-(L^R)}{\sigma^-(L^R)}
 =(-1)^{r+1}
 \begin{pmatrix}F_{r+1}&-F_{r+2}\\ F_r&-F_{r+1}\end{pmatrix}
 \vect{\rho(L)}{\sigma(L)} .
\end{equation}
The transformation is unimodular.
\end{proposition}

\begin{proof}
We use the classical Fibonacci determinant identity
\begin{equation}\label{eq:det}
 F_{h+1}F_j-F_{h+2}F_{j-1}=(-1)^{j-1}F_{h+2-j}
 \qquad (h\ge0,\ j\ge1).
\end{equation}
For fixed \(h\), both sides satisfy the Fibonacci recurrence in \(j\)
and begin with \(F_{h+1},-F_h\). At \(h=r,\ j=r+1\) this gives Cassini's identity
\begin{equation}\label{eq:cassini}
 F_{r+1}^2-F_rF_{r+2}=(-1)^r,
\end{equation}
so the determinant in~\eqref{eq:matrix} is \((-1)^{r+1}\).

A tile covering \(j-1,j\) now covers \(r+1-j,r+2-j\). Put \(k=r+2-j\).
Using~\eqref{eq:det} at \(h=r\) and \(h=r-1\), the displayed matrix
before the sign sends \((F_j,F_{j-1})^{\mathsf T}\) to
\((-1)^{j-1}(F_k,F_{k-1})^{\mathsf T}\). As
\((-1)^{r+1}(-1)^{j-1}=(-1)^k\), summation proves~\eqref{eq:matrix}.
For \(r=0,1\) both vectors vanish.
\end{proof}

\begin{corollary}[One residue]\label{cor:residue}
Write \([x]_m\) for the least nonnegative residue of \(x\) modulo \(m\ge1\).
At fixed weight \(r\), the residue of \(\rho^-(L^R)\) modulo \(F_{r+2}\)
determines the entire path. In fact,
\begin{equation}\label{eq:residue}
 \begin{aligned}
 \rho(L)&=[-F_{r+1}\rho^-(L^R)]_{F_{r+2}},\\
 C_L&=F_{r+1}-1-[-F_{r+1}\rho^-(L^R)]_{F_{r+2}} .
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
Multiply the first row of~\eqref{eq:matrix} by \(-F_{r+1}\).
Modulo \(F_{r+2}\) the second term vanishes and the coefficient of
\(\rho(L)\) becomes \((-1)^r F_{r+1}^2\equiv1\) by~\eqref{eq:cassini}.
Since \(0\le\rho(L)<F_{r+1}\le F_{r+2}\), the residue is the rank itself.
Now apply Proposition~\ref{prop:rank}. For the empty path the modulus is
\(1\) and the only residue is \(0\).
\end{proof}

\begin{example}\label{ex:reverse}
For \(L=221\), \(r=5\) and \(J(L)=\{2,4\}\), so \((\rho,\sigma)=(4,3)\).
The reversed path \(122\) has endpoints \(3,5\), giving
\((\rho^-,\sigma^-)=(-7,-4)=(8\cdot4-13\cdot3,5\cdot4-8\cdot3)\).
Thus \([-8(-7)]_{13}=4\) and \(C_L=8-1-4=3\), as in Table~\ref{tab:five}.
\end{example}

\newpage
\medskip
\noindent\textbf{Acknowledgment.} The authors thank Clark Kimberling for his
inspiring research on integer sequences and the
\href{https://oeis.org/}{On-Line Encyclopedia of Integer Sequences (OEIS)}
for being a valuable mathematical resource.
The authors used ChatGPT to assist with this research.

\smallskip
\noindent{\small When using a result from this paper, please cite the relevant theorem and the version of the paper used.}

\begingroup
\small
\phantomsection

\endgroup


\addcontentsline{toc}{section}{\refname}
\begin{thebibliography}{8}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\bibitem{csh}
L. Carlitz, Richard Scoville, and V. E. Hoggatt, Jr.,
\href{https://www.fq.math.ca/Scanned/10-1/carlitz1.pdf}{Fibonacci representations},
\emph{The Fibonacci Quarterly} \textbf{10} (1972), no.~1, 1--28.

\bibitem{add}
L. Carlitz, Richard Scoville, and Verner E. Hoggatt, Jr.,
\href{https://www.fq.math.ca/Scanned/10-5/carlitz6.pdf}{Addendum to the paper \textquotedblleft Fibonacci representations\textquotedblright},
\emph{The Fibonacci Quarterly} \textbf{10} (1972), no.~5, 527--530.

\bibitem{dek}
F. Michel Dekking,
\href{https://math.colgate.edu/~integers/v6/v6.pdf}{The structure of Zeckendorf expansions},
\emph{Integers} \textbf{21} (2021), Article \#A6, 10~pp.

\bibitem{kim}
Clark Kimberling,
\href{https://cs.uwaterloo.ca/journals/JIS/VOL11/Kimberling/kimberling719a.pdf}{Complementary equations and Wythoff sequences},
\emph{Journal of Integer Sequences} \textbf{11} (2008), Article 08.3.3, 8~pp.

\bibitem{lang}
Wolfdieter Lang,
\href{https://oeis.org/A317208/a317208.pdf}{The Wythoff and the Zeckendorf representations of numbers are equivalent},
in \emph{Applications of Fibonacci Numbers}, vol.~6, G.~E. Bergum, A.~N. Philippou,
and A.~F. Horadam (eds.), Kluwer, Dordrecht, 1996, 321--337.

\bibitem{allouchedekking}
Jean-Paul Allouche and F. Michel Dekking,
\href{https://doi.org/10.2140/moscow.2019.8.325}{Generalized Beatty sequences and complementary triples},
\emph{Moscow Journal of Combinatorics and Number Theory} \textbf{8}
(2019), no.~4, 325--341.

\bibitem{kim2023}
Clark Kimberling,
\href{https://doi.org/10.4171/EM/468}{Intriguing infinite words composed of zeros and ones},
\emph{Elemente der Mathematik} \textbf{78} (2023), no.~1, 1--8.

\bibitem{oeis}
The OEIS Foundation Inc.,
\emph{The On-Line Encyclopedia of Integer Sequences}.
Entries \href{https://oeis.org/A000045}{A000045} (Fibonacci numbers),
\href{https://oeis.org/A000201}{A000201} and \href{https://oeis.org/A001950}{A001950}
(lower and upper Wythoff sequences),
\href{https://oeis.org/A003849}{A003849} (Fibonacci word, binary coding),
\href{https://oeis.org/A189920}{A189920} (Zeckendorf representation),
\href{https://oeis.org/A189921}{A189921} and \href{https://oeis.org/A317208}{A317208}
(Wythoff representations).
Accessed 1 January 2027.
\end{thebibliography}
\end{document}